\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\kk}{\Bbbk}
\newcommand{\A}{\mathbb A}
\newcommand{\C}{\mathbb C}

\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Frac}{\operatorname{Frac}}

\newcommand{\dd}{\mathop{\mathrm D}}
\title{Monogenic towers and finite special images\protect\\in affine hypersurface deformations}
\author{An Ju}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We give an affine analogue of the deformation theory of hypersurface embeddings of Catanese and Lee. For a prescribed finite morphism from a smooth integral affine variety of dimension $n$ into affine $(n+1)$-space, we characterize its realization as the special map of an affine family which is an actual relative closed immersion away from the special parameter. The criterion is a tower of globally monogenic finite extensions from the reduced image algebra to the special source algebra. In particular every intermediate reduced special image is smooth and the special source algebra is finite free over the initial image algebra. The necessity uses a formal two-output divided-difference obstruction and a bounded parameter-adic relation-lift argument, controlled by the actual polynomial recovery identities of a finite set of affine algebra generators. The converse is an explicit deformation of the monic relations. A smooth finite \'etale double cover of smooth affine plane curves, multiplied by affine space, gives an explicit global Picard obstruction: its trace-zero module is a nontrivial line bundle, so even though no singular local image branch occurs, it cannot be the special map of such an affine family.
\end{abstract}
\noindent\textbf{2020 Mathematics Subject Classification.} 14D15, 14R10, 13B22, 14H60, 57K10.\par
\noindent\textbf{Keywords.} Deformation to hypersurface embedding; finite morphism; monogenic covering; formal saturation; Picard obstruction.

\section{An affine criterion}
Let $\kk$ be an algebraically closed field of characteristic zero, $n\geq2$. Let $W$ be a smooth integral affine $n$-fold with coordinate ring $A_0$ and let a specified finite morphism onto its reduced image be given by $n+1$ functions $B_i\in A_0$. Write
\[
   Z_0=\kk[B_1,\ldots,B_{n+1}]\subset A_0,
   \qquad Y_0=\Spec Z_0\subset\A^{n+1}.
\]
Since $A_0$ is finite over $Z_0$, the latter is an integral hypersurface algebra. In the following, a deformation is a family given by an affine finite-type $\kk[t]$-algebra $A$ with specified isomorphism $A/tA\simeq A_0$, with multiplication by $t$ injective on $A$, and by elements $U_i\in A$ reducing to the specified $B_i$. The actual punctured embedding condition is
\begin{equation}\label{eq:inverse}
 A[t^{-1}]=\kk[t,t^{-1},U_1,\ldots,U_{n+1}].
\end{equation}
Equivalently the map defined by these very functions over $\operatorname{Spec}\kk[t,t^{-1}]$ is a closed immersion into affine $(n+1)$-space over that base. This is not a generic field-generation condition. We only impose smoothness of the special source. Flatness at points of the special fiber, together with its geometric regularity, implies relative smoothness near every such point; global relative smoothness at nonzero-parameter points is not required.

\begin{theorem}[Affine necessity and sufficiency]\label{thm:criterion}
The following conditions on the specified map $W\to Y_0\subset\A^{n+1}$ are equivalent.
\begin{enumerate}
\item There exists an affine deformation just described satisfying \eqref{eq:inverse}.
\item There is an actual chain of subalgebras
\[
 Z_0\subset Z_1\subset\cdots\subset Z_r=A_0,
\]
where every extension $Z_j=Z_{j-1}[S_j]$ is an integral finite monogenic extension presented by a monic minimal polynomial over $Z_{j-1}$. Degree-one steps can be omitted.
\end{enumerate}
Each $Z_j$ in the constructed chain is an integral smooth complete intersection, and every monic stage is finite free of its relative field degree. In particular $A_0$ is finite free over $Z_0$ and
$\prod_{j=1}^r[\Frac Z_j:\Frac Z_{j-1}]=[\Frac A_0:\Frac Z_0]$.
\end{theorem}

The criterion uses global monogenic generators, not local monogenic presentations after changing the base or shrinking affine opens. The necessity proof uses both genuine recovery off the parameter and finiteness of the special map. The conclusion concerns the reduced special image $Y_0$, not the possible nonreduced special fiber of the scheme-theoretic total image.

\begin{corollary}[A global obstruction]\label{cor:global}
If the given finite map has a nonfree direct image module $A_0$ over $Z_0$, it has no deformation of the specified form, even when it is finite \'etale and both source and reduced image are smooth. In particular a nontrivial determinant line of a finite locally free direct image obstructs such a deformation.
\end{corollary}

Theorem~\ref{thm:criterion} is an affine formulation of a classical structural phenomenon. Catanese--Lee \cite[Theorem~2.4(A),(B)]{CL} study one-parameter deformations of generically finite morphisms to hypersurface embeddings for smooth projective families with ample canonical bundle on the special source. They prove smoothness of the reduced image, normally induced iterated smooth univariate coverings and a blow-up description; their converse includes line-bundle and section-extension hypotheses. Their Lemmas~3.5--3.6 and Proposition~3.7 use local plane branches and transverse slices to establish normality; Lemma~3.8, Remark~2.7 and the proof of Theorem~2.4 employ iterative parameter division and monic coverings, and the terminal nonsingularity gives intermediate smoothness. Here the source is affine, the special map is finite, and the actual affine punctured inverse gives a common finite recovery power which bounds all parameter-adic relation-lift steps. Coefficient representatives are actual polynomials; no separate projective global extension condition is needed for the converse. We do not claim the underlying covering principle or plane-branch strategy as new, nor remove ampleness from their unrestricted projective theorem. The particular local analytic smooth-branch assertion also appears in the explicit Laurent-cabling proof of Tang \cite[Lemma~2.1]{Tang}. Below we first give its formal counterpart, needed over the algebraic closure of a generic function field.

\section{A formal transverse two-output lemma}\label{sec:formal}
For a power series $f=f(s,t)$ define its actual divided difference
\[
 \dd f=\frac{f(s',t)-f(s,t)}{s'-s}\in\kk[[s,s',t]].
\]
The quotient includes the diagonal derivative by specialization.

\begin{lemma}[Formal reduced branch]\label{lem:local}
Let $f,g\in\kk[[s,t]]$ have a nonconstant special pair. If $t^b\in(\dd f,\dd g)$ in the original pair-variable complete ring for some $b\geq1$, then the completed special plane image ring is regular.
\end{lemma}
\begin{proof}
Center the special pair. If one special series is a parameter of order one, or if only one is nonconstant, the image ring is regular. Otherwise take the smaller positive order $p\geq2$ as the first coordinate; a formal parameter change independent of t, using a root of its unit, makes $f(s,0)=s^p$. Under a change of parameter the divided differences change by the common unit divided difference of that change. If the second series has only powers divisible by p the image is $\kk[[s^p]]$, regular. In the remaining case let $q>p$ be its first exponent not divisible by p.

\emph{Finite reconstruction.}
Over $R=\kk[[s,t]]$, formal Weierstrass preparation gives $R[[s']]/(\dd f)$ free of rank $p-1$, from the special series
$s'^{p-1}+s s'^{p-2}+\cdots+s^{p-1}$. The determinant $\mathcal N$ of multiplication by $\dd g$ in this algebra is $t^\alpha$ times a unit: multiplication by its actual witness for $t^b$ composes to $t^b I$, so the determinant divides $t^{b(p-1)}$ in the factorial ring R.

In the t-adic Laurent coefficient ring write
\[
 u=\phi(s,t)=s(f(s,t)/s^p)^{1/p}=s+O(t),
 \quad s=\psi(u,t)=u+O(t),\quad G(u,t)=g(\psi(u,t),t).
\]
The indicated t-adic inverse is unique. Over $\kk((u))[[t]]$ the distinct $p-1$ roots of the polynomial Weierstrass factor are $s'=\psi(\zeta u,t)$, $\zeta\in\mu_p\setminus\{1\}$. Hence
\[
 \mathcal N(\psi(u,t),t)=\prod_{\zeta\ne1}
        \frac{G(\zeta u,t)-G(u,t)}{\psi(\zeta u,t)-\psi(u,t)} .
\]
For each $\zeta\ne1$ let $a_\zeta$ be the first t-degree of its nonzero numerator, and $m_\zeta$ its first Laurent exponent at that degree. The denominator has t-degree zero and special leading part $(\zeta-1)u$. Comparing with $t^\alpha$ times a unit yields both equalities
\begin{equation}\label{eq:norm}
          \sum a_\zeta=\alpha,\qquad \sum(m_\zeta-1)=0.
\end{equation}
Only the total second sum is asserted.

Keep the t-coefficients of $\phi,G$ through $\alpha$, and cut each Laurent series at a sufficiently large positive exponent, retaining all negative exponents. Denote the finite Laurent polynomials by $\widetilde\phi,\widetilde G$. Form
\[
 \widetilde f=\widetilde\phi^p\pmod{t^{\alpha+1}},\qquad
 \widetilde g=\widetilde G(\widetilde\phi,t)\pmod{t^{\alpha+1}}.
\]
Use their unique truncated representatives through t-degree $\alpha$. At each of the finitely many retained t-degrees the composition requires only finitely many products of Laurent coefficients and finitely many derivatives of bounded order (Taylor expansion about the leading parameter $s$). The lower Laurent orders of all these factors are bounded uniformly in the cutoff. Consequently a sufficiently high discarded term can affect only arbitrarily high Laurent exponents; the negative orders of the reconstructed coefficients agree exactly with those of the original regular $f,g$ and vanish. The truncated Laurent-polynomial substitutions themselves are finite, including inverse powers, since one expands about the unit $s$ in the Laurent coefficient field at bounded t-degree. Thus $\widetilde f,\widetilde g$ are actual polynomials in $s,t$.

Their normalized Laurent recursion returns the truncated $\widetilde\phi,\widetilde G$ through that same t-degree. The first pairs $(a_\zeta,m_\zeta)$ remain unchanged: earlier t-coefficients were exactly $\zeta$-invariant and truncating by exponent preserves this, and the first distinguishing Laurent term is retained. Keep the special exponent q as well. The reconstructed determinant is a regular formal series and has exactly the orders in \eqref{eq:norm}; hence it is $t^\alpha$ times a formal unit. The finitely many polynomial coefficients lie in a finitely generated characteristic-zero field which embeds into $\C$; all the finite reconstruction and first-order identities remain true there. Analytic Weierstrass preparation gives the same determinant by uniqueness of preparation and of the formal expansion, so that it is analytically $t^\alpha$ times a unit. The actual adjugate identity (applied to the class of 1) gives saturation by $t^\alpha$ analytically. Thus the reconstructed pair is injective and immersive on a fixed small source disk for all sufficiently small nonzero t, including its diagonal derivative.

\emph{Analytic obstruction.}
This contradicts the analytic disk-limit theorem in Tang \cite[Lemma~2.1, pp.~4--5]{Tang}. For completeness we recall the relevant signed-cabling reasoning, without claiming new knot theory; see Rudolph \cite{Rudolph} for the connection with plane polynomial embeddings. Choose a small source radius $\epsilon$ first, then t sufficiently small. The curve $|\widetilde f|=\epsilon^p$ near the circle $|s|=\epsilon$ bounds a disk, since the radial derivative of $|s^p|^2$ is uniformly positive there and stays so on a narrow collar for the small deformation. Its injective immersed image is a proper embedded disk in a bidisk, with large enough second radius, transverse to the vertical boundary side. Smoothing corners away from that side gives a slice knot. The analytic near-identity root coordinate has a uniform inverse on this annulus (use local inverses on a slightly wider compact collar, or Rouch\'e for the unique near-identity preimage), so the boundary braid is $(u^p,G(u,t))$ at $|u|=\epsilon$.

Retain in G only the finitely many terms that are first lexicographic distinguishing Laurent monomials for some nontrivial $p$th root. For each pair the absolute Laurent tail at its first t-degree can be made smaller than a fixed fraction of its first term by the choice of $\epsilon$; then the higher t-terms are uniformly small on the fixed compact annulus. The same bounds control all retained subsets. Straight-line deletion of the other terms therefore cannot create any sheet collision. At successive retained exponents $m_i$, the stabilizer orders $d_i=\gcd(p,m_1,\ldots,m_i)$ strictly decrease from p to 1. Successive amplitudes are hierarchically small by choosing $\epsilon$ then t. A new retained monomial at the i-th step has winding $d_{i-1}/d_i$ along the previous core and meridional winding $m_i/d_i$ in the vertical framing, because $u^{d_i}$ parametrizes the new core once. The vertical small tube is well defined: previous core sheets at the same first coordinate are separated by a positive minimum and that coordinate is locally a parameter of the core. Adjusting to the zero-linking longitude adds an integral multiple of the longitudinal winding to the meridional winding. They remain coprime. The first retained term at t-degree zero is the first special nonmultiple exponent q; its torus knot $T(p/\gcd(p,q),q/\gcd(p,q))$ has both coprime windings greater than one. Subsequent cables may have either sign.

By Litherland \cite[Proposition~1 and Theorem~2]{Litherland}, the initial nontrivial torus knot has a nonzero Levine--Tristram signature jump at a root of unity of order $d>1$. It survives every subsequent signed $(m,k)$-cable with $m>1$, $(m,k)=1$: the signature formula is
$\sigma_{K_{m,k}}(\omega)=\sigma_K(\omega^m)+\sigma_{T(m,k)}(\omega)$
on the regular sides of roots of unity. Choose a lift of the jump under the m-th power which is not a torus Alexander root. If $(d,m)=1$ choose a lift of order d, coprime to m; if $(d,m)>1$ choose a primitive lift of order dm (possible by CRT), which contains a prime common to d and m with higher valuation than m, so cannot divide $m|k|$. Thus the torus term does not cancel the nonzero jump. This argument needs no sign restriction on k. The final knot therefore has a nonzero signature jump and cannot be slice. This contradicts the reconstructed disk and proves the formal lemma.
\end{proof}

\section{Recovery and a normality lemma for actual affine stages}\label{sec:bridge}
Assume condition (1) of Theorem~\ref{thm:criterion}. Let $X=\Spec A$. At any point of $X_0=W$, the base local ring is the DVR $\kk[t]_{(t)}$. Torsion-freeness by the nonzerodivisor t gives flatness there, and the geometrically regular special fiber implies smoothness of the finite-presentation morphism at this point. This gives relative smoothness of dimension n near every special point. In particular the relative pair space $X\times_{\A^1}X$ has local dimension $2n+1$ near any closed pair of special points. Its use does not require the entire punctured source to be smooth.

Choose finite $\kk[t]$-algebra generators $a_1,\ldots,a_M$ of A. By \eqref{eq:inverse} and injectivity of localization, for one fixed integer $L\geq1$ we have actual global recovery
\begin{equation}\label{eq:recovery}
       t^L a_i=Q_i(t,U_1,\ldots,U_{n+1}),\quad
                 Q_i\in\kk[t,Y_1,\ldots,Y_{n+1}].
\end{equation}
The reductions of the $a_i$ generate $A_0$. Their relative differentials span the special source cotangent spaces, so they provide recovery of a genuine local coordinate when chosen with independent differential, not just of a formally adjoined parameter.

We shall use successive augmented lists of actual elements of A, always containing the original $n+1$ elements. Write V for such a list, $V^0$ for its special values and $Z=\kk[V^0]$. Finiteness persists because $Z$ contains $Z_0$. In the initial list the exact kernel of the special coordinate evaluation is the single irreducible polynomial $M_0$, since the ambient polynomial ring has dimension $n+1$ and the integral image dimension n. Later, suppose a current list has $n+1+j$ entries, its special image is an integral complete intersection, and a normal predecessor (with one fewer label) is given by its $j$ previous defining equations. Suppose also that the $j$ preceding equations have actual deformed graph identities on the current list whose reductions at t=0 are exactly these predecessor equations. We prove normality of the current special image, with the initial hypersurface interpreted as the case $j=0$ without a predecessor.

\subsection{Equal-pair components and normalization}
We use classical divided-difference and equal-pair ideas (cf.~\cite{Ronga,NBPS}). The actual equalities of two full current tuples imply t=0 for any off-diagonal solution, by \eqref{eq:inverse}. On the initial list they are $n+1$ equations in the relative pair space. On a later list, at a special equal pair over a smooth predecessor point, telescope differences of the $j$ actual preceding graph identities in the $n+1+j$ output variables. Their coefficient matrix at the equal special tuple is the partial-derivative matrix of the predecessor equations, of rank j. A unit $j$-minor in the actual pair neighborhood eliminates precisely j equality equations. Thus in both cases the local pair ideal is generated by $n+1$ equations in a relative pair neighborhood of dimension $2n+1$. Every reduced off-diagonal pair component through such a point has dimension at least n by height, at most n by the finite special map, and its two projections dominate the integral source special fiber. On each such component, the finite normalization lifts of the two projection maps agree on the dense isomorphism locus, hence everywhere by separatedness. (The source special fiber is normal and the finite special map lifts finitely and surjectively onto the normalization.) This proves singleton normalization fibers over closed points of the initial image, and over the smooth-predecessor open in a later image.

An integral complete intersection is $S_2$; hence if current image were nonnormal, some nonregular prime divisor D would exist. In the later case it maps finitely onto a divisor of the normal predecessor, smooth at its generic point. The preceding singleton statement gives a unique normalization divisor with equal residue field above generic D: in characteristic zero every residue extension is separable, so larger residue degree would contradict the proved closed-point fibers.

\subsection{A nonregular completed transverse plane branch}
In the initial case choose $n-1$ among the output coordinate labels $z_i$ whose restricted differentials are independent on D, and retain the other two $v,w$. In the later case choose $n-1$ such labels among predecessor outputs independent on its image divisor; choose one further predecessor label v extending them to a cotangent basis of the smooth predecessor. The new label w stays free. The previous j equations then have a unit partial minor in the j omitted predecessor coordinate labels. Indeed the ambient coordinate differentials span, and the predecessor conormal exact sequence and the chosen basis give independence of that complementary derivative minor. The $z_i$-differentials remain independent on a source divisor lying above D by finite separable residue extension.

Set $K=\kk(z_1,\ldots,z_{n-1})$ and form the generic curve slice by localizing at the nonzero polynomials in these labels. The local ring of the generic target divisor is unchanged and becomes a nonregular curve point. Extend to $\bar K$ and choose a geometric target point and a corresponding source point on the selected divisor. Normalization of this reduced curve remains normalization after the extension: over a perfect field a normal curve is smooth, and the finite normalization stays birational componentwise off its finite exceptional locus. The unique normalization point and equal residue field persist on the selected geometric branch (tensor the original finite separable residue fields). Thus the local target ring T is a domain, nonregular by the separable smoothness criterion, with a finite local DVR normalization and equal residue. Its completion injects into the unique complete DVR by flatness of finite completion, since the induced maximal-ideal topology on that DVR is its ordinary topology. Hence $\widehat T$ is itself a nonregular domain.

At the source point the $n-1$ chosen differential rows are independent so the local generic curve is smooth. Choose a generator $a_{i_*}$ among those in \eqref{eq:recovery} whose special differential completes those rows in the source cotangent space. The source completion is $\bar K[[s]]$ with local parameter $s=a_{i_*}-a$, where a is its value. Finiteness gives its structure as a finite $\widehat T$-algebra: it is the selected local-completion factor of the finite completed source algebra. The map $\widehat T\to\bar K[[s]]$ is injective: any nonzero prime kernel would be maximal in the one-dimensional domain, forcing the regular one-dimensional source completion to be finite over a field. Fixing the z-values and, in the later case, eliminating the j omitted predecessor variables by their unit derivative minor shows $\widehat T$ is the completed plane image ring in these two retained outputs v,w. It need not have a degree-one source cover.

\subsection{True formal recovery on the actual family}
We now take the corresponding geometric point of the actual source after base change from $\kk$ to $\bar K$. Its completion, by relative smoothness at t=0, is a formal power series ring in n relative variables and t. The actual family functions $z_i(V)$ and $a_{i_*}$ have independent relative differentials at the special point. Hence these n functions centered at their values, together with t, are a formal coordinate system. Fix the same $z_i$ values and retain $a_{i_*}=a+s$. This gives a formal slice with coefficient ring $\bar K[[s,t]]$ of the actual source. Center the retained outputs v,w to obtain $f(s,t),g(s,t)$; at t=0 their image ring is the nonregular completed branch just proved. Every omitted predecessor output, if present, is a formal function of those two series and t, by implicit solving of the actual preceding graph equations with the same unit omitted-coordinate minor. Thus its pair difference belongs to the ideal generated by the two retained series differences (since t and the fixed z-values agree). This follows by ordinary telescoping formal power series in the centered arguments. Consequently every original output difference lies in this ideal.

Subtract the true recovery identity \eqref{eq:recovery} for $a_{i_*}$ at the two formal parameters. Its left side is $t^L(s'-s)$. Its right side lies in the actual ideal of the two retained differences. Cancel the common nonzerodivisor $s'-s$ in the complete pair-variable domain. This establishes
\[
                          t^L\in(\dd f,\dd g),
\]
not merely absence of distinct equal pairs. The formal transverse Lemma~\ref{lem:local} contradicts the nonregular image branch. Thus the current special complete-intersection image is normal, both initially and for every augmented stage satisfying the specified graph hypotheses.

\section{A finite parameter-adic termination argument}\label{sec:tad}
The following elementary lemma will replace a potentially infinite succession of parameter divisions by a fixed bound from the actual inverse.

\begin{lemma}[Approximate relation lifts]\label{lem:approx}
Let V be a current actual list in A containing the original outputs, with special algebra $Z=\kk[V^0]\subset A_0$ and exact polynomial kernel $I=(M_0,\ldots,M_j)$. Suppose there are polynomials $P_i(t,Y)$ with $P_i(0,Y)=M_i(Y)$ and
$P_i(t,V)\in t^{L+1}A$ for all i. Then $Z=A_0$.
\end{lemma}
\begin{proof}
Regard any recovery \eqref{eq:recovery} as a polynomial R in t and the current labels. If its least t-degree $m<L$ has coefficient $R_m(Y)$, then $R_m(V^0)=0$. More explicitly after removing lower powers the actual evaluation still agrees with $t^L a_i$ modulo $t^{L+1}A$; divide the identity by $t^m$, using that t is regular, and reduce mod t. Thus $R_m\in I$, so choose $R_m=\sum Q_i M_i$ and subtract $t^m\sum Q_i P_i$ from R. Its coefficient at m cancels as an exact polynomial in the abstract labels, and its actual value still agrees with $t^L a_i$ mod $t^{L+1}A$. Iterate for the finitely many $m<L$. Comparing the coefficient at t-degree L after cancelling $t^L$ in A and reducing modulo t gives $a_i\bmod t\in Z$ (if this residue was zero the inclusion is automatic). All these residues generate $A_0$. No t-adic completeness or convergence is required.
\end{proof}

Initially the normal ring $Z_0$ has exact relation $M_0$ by Section~\ref{sec:bridge}. Inductively suppose the current list consists of all original outputs and j auxiliary elements $g_1,\ldots,g_j\in A$ with special values $S_i$. Its special algebra $Z_j$ is normal, with exact special presentation
\begin{equation}\label{eq:presentation}
    Z_j=\kk[Y_1,\ldots,Y_{n+1},V_1,\ldots,V_j]/(M_0,\ldots,M_j),
\end{equation}
and for $i<j$ it has true graph identities $P_i(t,V)=0$ with special reductions $M_i$. For $j\geq1$ the last equation $M_j$ is monic in the last introduced coordinate over the preceding special algebra. All field extensions in the construction are inside $K=\Frac A_0$. Write $K_j=\Frac Z_j$.

If $K_j=K$, integrality and normality imply $Z_j=A_0$ and terminate. Suppose otherwise. Evaluate $M_j$ on the actual current list: it lies in $tA$. Examine divisibility by t only through $t^{L+1}A$. If the residual is not divisible by $t^{L+1}$, it has a first nonzero coefficient $c\in A_0$ at order $1\leq a\leq L$ by exact division by $t^a$ in A and reduction. If $c\in K_j$, then $c\in Z_j$ by integrality of $A_0$ over $Z_j$ and normality. Choose a polynomial representative $H$ in the special current labels and subtract $t^a H(V)$ from the residual. Its actual t-order strictly increases (our stopping test is just divisibility through $L+1$; no separatedness assumption on A). Within at most L such subtractions, either the residual belongs to $t^{L+1}A$ or it has first coefficient $c\notin K_j$ at an order $a\leq L$.

The former case yields an approximate last relation $P_j=M_j-\sum_b t^b H_b$, reducing to $M_j$ and evaluating into $t^{L+1}A$; all preceding actual graph identities meet the same bound. Lemma~\ref{lem:approx} would imply $Z_j=A_0$, contrary to the proper-field hypothesis. Thus an actual first coefficient outside the field is obtained. Define
\[
 g_{j+1}=t^{-a}\big(M_j(V)-\sum_b t^b H_b(V)\big)\in A .
\]
This is exact division in A by a regular element; its special value $S_{j+1}=c\notin K_j$ is integral over $Z_j$. Its true graph equation
\begin{equation}\label{eq:graph}
 P_j(t,Y,V_{j+1})=M_j(Y)-\sum_b t^b H_b(Y)-t^a V_{j+1}
\end{equation}
vanishes on the actual enlarged list (here Y denotes all preceding labels), and specializes to precisely $M_j$. The monic minimal polynomial of $S_{j+1}$ over $K_j$ has coefficients in the normal $Z_j$ by integrality. Lift these coefficients to polynomial representatives in all preceding labels; the resulting polynomial $M_{j+1}$ gives exactly the next quotient $Z_j[V_{j+1}]/(M_{j+1})$ by monic division and field minimality. In particular it is a finite free nontrivial extension, an integral complete intersection, and satisfies $S_2$. The special map remains finite because it still contains the original finite special system, and the punctured family still embeds on the original list. All $j+1$ preceding identities, including \eqref{eq:graph}, are actual and specialize to the exact predecessor equations. Thus Section~\ref{sec:bridge} proves normality of the new stage. This completes the induction.

The increasing degrees $[K_j:K_0]$ divide the fixed finite $[K:K_0]$ and strictly increase in every proper-field step. Hence the construction terminates; normality at full field gives $Z_r=A_0$. The product of the relative monic degrees is exactly the finite degree of the given map. Their free monic bases concatenate to a free module basis over $Z_0$.

\subsection{All special intermediate stages are smooth}
The final exact presentation \eqref{eq:presentation} is that of the smooth $A_0$, of dimension n in $n+1+r$ coordinate labels. The derivative rows of its $r+1$ defining relations are independent at every closed point by the complete-intersection Jacobian criterion. For any $j\leq r$ the first $j+1$ rows depend only on the original $n+1$ and first j auxiliary labels. Every closed point of $\Spec Z_j$ has a lifted point from the final source by finiteness and surjectivity. Thus at that point the first $j+1$ rows already have rank $j+1$ in the first $n+1+j$ labels. The intermediate complete intersection is smooth. In particular $Y_0$ is smooth. This proves necessity in Theorem~\ref{thm:criterion}, and already proves Corollary~\ref{cor:global}.

\section{The converse as an actual affine construction}\label{sec:converse}
Suppose conversely an actual monogenic chain is specified. Lift the coefficients of each monic relation to polynomials in previous labels. By monic division the presentations \eqref{eq:presentation} are exact. The final special presentation is a smooth integral complete intersection; in particular its entire derivative matrix in the $n+1+r$ labels has rank $r+1$ everywhere. Define the actual family algebra
\begin{equation}\label{eq:model}
 A=\frac{\kk[t,Y,V_1,\ldots,V_r]}
 {(M_0(Y)-tV_1,M_1(Y,V_1)-tV_2,\ldots,
   M_{r-1}(Y,V_1,\ldots,V_{r-1})-tV_r,M_r(Y,V_1,\ldots,V_r))}.
\end{equation}
For $r=0$ use $A=\kk[t,Y]/(M_0)$. At t=0 this is exactly the specified $A_0$, with the specified original map on the Y-labels. At every point of that special fiber the relative derivative matrix has rank $r+1$ (it reduces to the full special matrix), so the relative Jacobian criterion gives smoothness near that point over the parameter line. In particular t is a nonzerodivisor globally: a nonzero element killed by t would have a nonzero localization at a point of its cyclic module's support in V(t), contradicting relative flatness there.

When t is invertible the actual graph equations solve successively
$V_1=t^{-1}M_0(Y), V_2=t^{-1}M_1(Y,V_1)$, and so on for all auxiliary variables. Substituting in the final relation is exact elimination over $\kk[t,t^{-1}]$. Thus $A[t^{-1}]=\kk[t,t^{-1},Y]$ as generated subalgebra of A with t inverted, proving the precise condition \eqref{eq:inverse}, with the original Y-labels as the prescribed output functions. The reduced special map is the original finite map, and Theorem~\ref{thm:criterion} follows. This affine construction is the direct analogue of Catanese--Lee's iterative deformation equations \cite[Theorem~2.4(B)]{CL}; polynomial representatives of coefficients supply the affine version of their extension data. We have not asserted global smoothness at all nonzero parameter values, or integrality of the entire total family.

\section{An explicit smooth global obstruction}\label{sec:example}
Consider the smooth affine curves
\[
 E^\circ:\ y^2=x(x-1)(x-2),\qquad
 C^\circ:\ v^2=(u^2-1)(u^2-2).
\]
The right-hand sides are squarefree nonsquares in characteristic zero, so both affine curves are smooth integral. For $n\geq2$ take $z=(z_1,\ldots,z_{n-1})$ and define
\[
 Y=E^\circ\times\A^{n-1}\subset\A^{n+1}_{x,y,z},\qquad
 W=C^\circ\times\A^{n-1}\subset\A^{n+1}_{u,v,z}.
\]
The prescribed map is the actual polynomial map
\begin{equation}\label{eq:example}
            \pi:(u,v,z)\longmapsto(u^2,uv,z).
\end{equation}
We prove it is a finite \'etale degree-two map which cannot occur as the special map of a family in Theorem~\ref{thm:criterion}.

Put $R=\kk[x,y]/(y^2-x(x-1)(x-2))$ and $I=(x,y)\subset R$, the invertible ideal of the smooth point $P=(0,0)$. Direct multiplication gives
\[
 I^2=(x^2,xy,y^2)=x(x,y,(x-1)(x-2))=xR,
\]
because $(x-1)(x-2)=x(x-3)+2$. Thus multiplication followed by division by x yields an isomorphism $I\otimes_R I\simeq R$. But $I$ is not principal: the smooth projective completion $E$ is a genus-one cubic with single point $\infty$ at infinity; a generator of the ideal of P on the affine curve would have divisor $P-\infty$ on E, hence a nonconstant rational function of pole degree one, impossible for a genus-one smooth projective curve. This is a nontrivial 2-torsion line bundle.

Write $S=\kk[u,v]/(v^2-(u^2-1)(u^2-2))$. The map $R\to S$ sending $x$ to $u^2$, $y$ to $uv$ is injective, since $u^2$ is transcendental and the integral curve rings have dimension one. Under $(u,v)\mapsto(-u,-v)$ an element of S has unique polynomial expansion $A(u)+v B(u)$. Its invariant part lies in the subalgebra generated by $u^2,uv$ and hence equals R. The anti-invariant part is generated by $u,v$ over R, and equals $I/u\cong I$ inside the fraction field of S: $x/u=u$ and $y/u=v$. The product of two anti-invariant elements is $ab/u^2=ab/x\in R$ for $a,b\in I$, giving exactly the above trivialization. Thus
\[
                    S=R\oplus I
\]
as R-module and with the indicated quadratic algebra multiplication. Locally trivializing I gives $R[T]/(T^2-c)$ with c a unit; this is \'etale and finite free locally of rank two. The trace-zero summand is I, either by this local presentation or by the involution. Both claims persist on the product in \eqref{eq:example}. The invertible module $I'=I\otimes_R R[z]$ is still nontrivial, because pullback along the zero z-section recovers I.

Since $I'$ is nonfree, $R[z]\oplus I'$ is not a free $R[z]$-module: its top exterior power is the nontrivial line $I'$. Corollary~\ref{cor:global} already excludes the given special map. Alternatively its field degree exactly two forces any nontrivial tower to have exactly one quadratic step. A single generator would be $a+\ell$ with $a\in R[z]$, $\ell\in I'$. It generates the same algebra as $\ell$, every odd power of which belongs to $R[z]\ell$ and every even power to $R[z]$. The trace-zero module would consequently be generated by one element, impossible for the nontrivial invertible module $I'$.

This example separates global affine deformation from local smoothness, even local \'etaleness. The Picard/Steinitz obstruction to global monogenicity is classical; see Arpin--Bozlee--Herr--Smith \cite[Proposition~3.13]{ABHS1} and \cite[Theorem~4.15 and Lemma~4.18]{ABHS2} for determinant classes and twisted monogenic quadratic covers. Our use is the obstruction to the prescribed actual affine deformation. It is a prescribed finite map of smooth affine varieties, not a claim that W itself has no embedding, no local analytic deformation, or no deformation with larger codimension. In the projective covering theory of Catanese--Lee nontrivial line bundles are intrinsic data; the requirement of globally defined affine output functions and actual recovery here makes the free monogenic-tower condition substantive.

\section{Scope}
The finite-special-image condition is used in normalization, dimension of pair components, integrality for parameter-adic residue subtraction, and finite field-degree termination. Actual recovery in the punctured family is used on the completed transverse slices and in bounding parameter-adic relation lifts by a single finite L. These two requirements cannot simply be dropped and replaced by generic field generation, or by pointwise injectivity on a collection of fibers. The fixed nonzerodivisor and smooth special source are the assumptions used to obtain relative smoothness near its points and to divide actual recovery identities; source-total smoothness alone need not guarantee a smooth special fiber. The conclusions apply to the reduced special images, not automatically to the scheme-theoretic possibly nonreduced special fiber of the total image.

The local two-coordinate argument is specific to one excess target output: the actual polynomial family $(s^2,s^3,ts)$ is an embedding away from t=0 with finite cusp image at t=0, so there is no analogous arbitrary extra-slot conclusion. Conversely $(s^p,ts)$ has a multiply parametrized smooth special reduced image; the local theorem does not demand primitive special parametrization. The affine criterion does not replace the projective line-bundle structure theorem in \cite{CL}, claim unrestricted affine embedding rectification, or imply monogenic factorizations for all finite smooth maps.

\section*{Research direction and use of generative AI}
An Ju set the research direction and selected the problem area.
OpenAI's ChatGPT was used extensively for literature searches,
formulation of the results, proof development, drafting and revision.
The mathematical arguments and text were generated primarily by AI.
Separate AI-assisted checks do not constitute human peer review
or formal proof verification.

\end{document}